\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{010}
\newcommand{\PLversion}{1.0.4}
\DeclareMathSizes{10}{10}{8}{7}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={A Uniform Cubic Lower Bound for Latin Rectangle Imbalance},pdfauthor={Troy Valiyaparampil},
  pdfsubject={A signed cut argument giving the same cubic leading constant for every fixed number of rows in a Latin rectangle.},
  pdfkeywords={Latin rectangle, spatial balance, cut metric, taxicab distance, MSC 05B15, 05C12}}
\title{A Uniform Cubic Lower Bound for\\Latin Rectangle Imbalance}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
For every \(k\times n\) Latin rectangle with \(k\ge1\), its
unordered-pair imbalance \(I\) satisfies
\(12I\ge n^3-n-2kn(n+1)\). For each fixed positive row count,
the limit inferior of the minimum imbalance divided by \(n^3\)
is therefore at least \(1/12\), independently of the row count.
The proof assigns opposite signs to the two halves of one row.
A cut expansion of the line metric makes every row's signed
energy nonnegative. The chosen row alone supplies the cubic term.
The finite inequality and its rational epsilon form are formalized
in Lean.
\end{abstract}
\PLsubjects{Latin rectangle, spatial balance, cut metric, taxicab distance}{05B15, 05C12}

\section{Rectangle imbalance}

Let \(L\) be a \(k\times n\) array on the symbols \(0,\ldots,n-1\),
with no repetitions in any row or column. For each row \(i\),
let \(p_i(u)\) be the column of symbol \(u\) in that row.
Each \(p_i\) is a permutation of \(0,\ldots,n-1\). The column
condition says that for a fixed symbol \(u\), the positions
\(p_i(u)\) are distinct as \(i\) varies.
Following D\'iaz, Le Bras and Gomes \cite{diaz} and Li and Ganesh
\cite{li}, set
\[
 d(u,v)=\sum_{i=1}^k |p_i(u)-p_i(v)|,\qquad
 t=\frac{k(n+1)}{3},\qquad I(L)=\sum_{u<v}|d(u,v)-t|.
\]
For \(n\ge2\), \(t\) is the mean of \(d(u,v)\) over unordered
distinct pairs \cite[Proposition~1]{diaz}.

Li and Ganesh prove cubic growth of the minimum imbalance for
each fixed row count. Their pigeonhole proof gives limiting lower
constants \(4/375\) for \(k=2\) and \(k/(12\cdot4^k)\) for
\(k\ge3\) \cite[Theorem~5 and Remark~7]{li}. We give a bound with
a common leading constant.

\begin{theorem}\label{thm:finite}
For every \(k\times n\) Latin rectangle \(L\) with \(k\ge1\),
\[
 12I(L)\ge n^3-n-2kn(n+1).
\]
\end{theorem}

\begin{theorem}\label{thm:eventual}
For each integer \(k\ge1\) and each rational \(\varepsilon>0\),
there is an integer \(N\) such that for every \(n\ge N\) and every
\(k\times n\) Latin rectangle \(L\),
\[
 I(L)\ge (1/12-\varepsilon)n^3.
\]
\end{theorem}

\section{Signed row energy}

The aim is to make one row contribute a cubic term without
letting the other rows cancel it. Take rational weights \(x_u\) with \(\sum_u x_u=0\), and let
\(p\) be a row permutation. Use ordered pairs to define
\[
 E_p(x)=-\sum_{u,v}x_u x_v|p(u)-p(v)|.
\]
For \(0\le r<n\), the cut at \(r\) separates the columns less
than \(r\) from the remaining columns. The number of cuts
separating two columns equals their absolute difference. If
\(M_r=\sum_{p(u)<r}x_u\), the sum of the weights on the other
side is \(-M_r\). In the ordered-pair energy, the contribution
from a cut is \(-2M_r(-M_r)=2M_r^2\). Thus
\begin{equation}\label{eq:cuts}
 E_p(x)=2\sum_{r=0}^{n-1}M_r^2\ge0.
\end{equation}
The TrureTuring proof of the perfect-balance dimension bound
uses this cut identity with weights linear in the position in
one row \cite{trureturing}. We use the sign of the position
relative to the median.

In the first row, set \(x_u=1\) when \(2p_1(u)+1<n\), set
\(x_u=-1\) when \(2p_1(u)+1>n\), and set \(x_u=0\) at equality.
The two halves have equal size, so \(\sum_u x_u=0\) and
\(|x_u|\le1\). In the first row the prefix sum at cut \(r\)
is \(\min\{r,n-r\}\). This holds for even \(n\) because the
prefix increases by one in the first half and decreases by one
in the second. For odd \(n\), the middle zero gives two equal
central prefix sums. Write \(E_i(x)\) for the energy of row \(i\).
The cut identity and the sum of squares give
\begin{equation}\label{eq:median}
 E_1(x)=2\sum_{r=0}^{n-1}\min\{r,n-r\}^2
 =\begin{cases}
 n(n^2+2)/6 &n\ \mathrm{even},\\
 n(n^2-1)/6 &n\ \mathrm{odd}.
 \end{cases}
\end{equation}

For example, take \(p_1(u)=u\) and \(p_2(u)=(u+1)\bmod5\).
At cut \(2\), the first row has accumulated two positive weights,
whereas the second has one of each sign. Squaring the heights in
Figure~\ref{fig:cuts} and doubling gives \(E_1=20\) and \(E_2=6\).

\begin{figure}[!htb]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(444,99)
\PLat{102}{93}{Row \(1\), symbols in column order}
\PLbar{18}{64}{34}{16}{ice}\PLat{35}{72}{\(0\)}
\PLat{17}{7}{\(0\)}
\PLbar{54}{64}{34}{16}{ice}\PLat{71}{72}{\(1\)}
\PLat{53}{7}{\(1\)}
\put(0,0){\PLpaint{sea}{\linethickness{1.15pt}\qbezier(17,30)(35,36.5)(53,43)}}
\PLbar{90}{64}{34}{16}{ice}\PLat{107}{72}{\(2\)}
\PLat{89}{7}{\(2\)}
\put(0,0){\PLpaint{sea}{\linethickness{1.15pt}\qbezier(53,43)(71,49.5)(89,56)}}
\PLbar{126}{64}{34}{16}{ice}\PLat{143}{72}{\(3\)}
\PLat{125}{7}{\(3\)}
\put(0,0){\PLpaint{sea}{\linethickness{1.15pt}\qbezier(89,56)(107,56)(125,56)}}
\PLbar{162}{64}{34}{16}{ice}\PLat{179}{72}{\(4\)}
\PLat{161}{7}{\(4\)}
\put(0,0){\PLpaint{sea}{\linethickness{1.15pt}\qbezier(125,56)(143,49.5)(161,43)}}
\PLbar{12}{30}{160}{.45}{sea}\PLat{184}{7}{\(r\)}
\PLdot{17}{30}{sea}{4}\PLat{17}{38}{\scriptsize \(0\)}
\PLdot{53}{43}{sea}{4}\PLat{53}{35}{\scriptsize \(1\)}
\PLdot{89}{56}{sea}{4}\PLat{89}{48}{\scriptsize \(2\)}
\PLdot{125}{56}{sea}{4}\PLat{125}{48}{\scriptsize \(2\)}
\PLdot{161}{43}{sea}{4}\PLat{161}{35}{\scriptsize \(1\)}
\PLat{324}{93}{Row \(2\), symbols in column order}
\PLbar{240}{64}{34}{16}{ice}\PLat{257}{72}{\(4\)}
\PLat{239}{7}{\(0\)}
\PLbar{276}{64}{34}{16}{ice}\PLat{293}{72}{\(0\)}
\PLat{275}{7}{\(1\)}
\put(0,0){\PLpaint{hot}{\linethickness{1.15pt}\qbezier(239,30)(257,23.5)(275,17)}}
\PLbar{312}{64}{34}{16}{ice}\PLat{329}{72}{\(1\)}
\PLat{311}{7}{\(2\)}
\put(0,0){\PLpaint{hot}{\linethickness{1.15pt}\qbezier(275,17)(293,23.5)(311,30)}}
\PLbar{348}{64}{34}{16}{ice}\PLat{365}{72}{\(2\)}
\PLat{347}{7}{\(3\)}
\put(0,0){\PLpaint{hot}{\linethickness{1.15pt}\qbezier(311,30)(329,36.5)(347,43)}}
\PLbar{384}{64}{34}{16}{ice}\PLat{401}{72}{\(3\)}
\PLat{383}{7}{\(4\)}
\put(0,0){\PLpaint{hot}{\linethickness{1.15pt}\qbezier(347,43)(365,43)(383,43)}}
\PLbar{234}{30}{160}{.45}{sea}\PLat{406}{7}{\(r\)}
\PLdot{239}{30}{hot}{4}\PLat{239}{38}{\scriptsize \(0\)}
\PLdot{275}{17}{hot}{4}\PLat{275}{25}{\scriptsize \(-1\)}
\PLdot{311}{30}{hot}{4}\PLat{311}{38}{\scriptsize \(0\)}
\PLdot{347}{43}{hot}{4}\PLat{347}{35}{\scriptsize \(1\)}
\PLdot{383}{43}{hot}{4}\PLat{383}{35}{\scriptsize \(1\)}
\end{picture}
\figtitle{fig:cuts}{Signed prefix sums \(M_r\) at the left edge of column \(r\).
The weights of symbols \(0,1,2,3,4\) are \(1,1,0,-1,-1\) in both rows.}
\end{figure}

\section{The finite and asymptotic bounds}

The zero-sum condition allows subtraction of \(t\) from each
distance in the total signed energy, since the constant term
is a multiple of \((\sum_u x_u)^2\). Hence
\[
 \sum_{i=1}^k E_i(x)=-\sum_{u,v}x_u x_v\bigl(d(u,v)-t\bigr).
\]
For \(u\ne v\), each summand is at most \(|d(u,v)-t|\) by
\(|x_u x_v|\le1\). The off-diagonal ordered sum contributes
at most \(2I(L)\). On the diagonal, \(d(u,u)=0\), so the
contribution is \(t\sum_u x_u^2\le tn\). Each row energy is
nonnegative by \eqref{eq:cuts}, so \eqref{eq:median} gives
\[
 \frac{n(n^2-1)}6\le E_1(x)\le \sum_{i=1}^k E_i(x)
 \le 2I(L)+\frac{kn(n+1)}3.
\]
This proves Theorem~\ref{thm:finite}. In Figure~\ref{fig:cuts},
the mean and total deviation are \(t=4\) and \(I(L)=12\), giving
\(20=E_1\le 20+6\le 2\cdot12+5\cdot4=44\).

For \(n\ge1\) the subtracted terms obey
\(n+2kn(n+1)\le(1+4k)n^2\). Any positive integer \(N\) exceeding
\((1+4k)/(12\varepsilon)\) therefore suffices in
Theorem~\ref{thm:eventual}. At each fixed \(k\) there are Latin
rectangles for every \(n\ge k\), for example the first \(k\) rows
of the cyclic addition table. As positive rational \(\varepsilon\)
can be arbitrarily small, this gives the limit inferior bound in
the abstract. The leading constant is independent of \(k\),
while the threshold \(N\) depends on \(k\) and \(\varepsilon\).

\section*{Related work}

For two rows, Li and Ganesh prove that the normalized minimum
has a limit and give an upper bound of approximately \(0.1196\)
from a permuton \cite[Section~8]{li}. The present lower bound
places that limit at least at \(1/12\). Problem 011 subsequently improves
the two-row estimate using a minorant of the distance shortfall
\cite{later}. Historical priority for the uniform bound remains
undetermined.

\section*{Concluding remarks}

The median signs give one row energy of order \(n^3\). Every other
row has nonnegative energy, and the diagonal allowance \(tn\) grows
only quadratically for fixed \(k\). Whether the same leading constant can be improved for
all fixed row counts remains undecided here.

\section*{Verification}

Lean~4.36.0 checks the two theorem statements using row
permutations and the distinct-position condition, with the
imbalance summed over unordered distinct pairs. It also checks
the cut identity and the exact even and odd energy formulas.
The formal proof of the cut identity uses squared differences
of threshold indicators and was written independently of the
TrureTuring source. The
\href{https://github.com/troytsv/project-lemma/tree/latin-rectangle-imbalance-v1.0.4/problems/010-latin-rectangle-imbalance}{tagged source}
contains the theorem contracts, replay instructions and the
numerical checks in \texttt{check\_examples.py}.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/latin-rectangle-imbalance-v1.0.4}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex helped select the problem, reviewed prior work, developed the proofs, formalized the results in Lean and drafted the paper.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}